\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.03in,vmargin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An Asymptotic Form of the Hadamard Conjecture},
 pdfauthor={Caden Young},pdfkeywords={partial Hadamard matrices, binary codes, orthogonal sign vectors}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\one}{\mathbf 1}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks[2]
\title{An Asymptotic Form of the Hadamard Conjecture}
\author{Caden Young}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For every positive multiple $n$ of four, there are at least $n-O(n^{3/4})$
pairwise orthogonal vectors in $\{-1,1\}^n$. Thus a partial Hadamard matrix
with a prescribed number of columns can have asymptotically as many rows
as columns. We construct a square sign matrix whose row Gram matrix differs
from $nI$ in just two directions within each block. Two rectangular arrays
of signs supply the missing terms. As a consequence, binary codes of length
$n$ and minimum distance $n/2$ attain the Plotkin bound up to an additive
$O(n^{3/4})$.
\end{abstract}

\section{Introduction}
How many mutually orthogonal sign vectors can one find in dimension $n$?
Write $R(n)$ for the maximum. Equivalently, $R(n)$ is the largest $r$ for
which some $A\in\{-1,1\}^{r\times n}$ satisfies $AA\T=nI_r$. Such an $A$
is a \emph{partial Hadamard matrix}. If $r\ge3$, changing column signs makes
the first row constant. The second then splits the columns into equal
halves, and the third is balanced on each half. Hence $4\mid n$.

The Hadamard conjecture asserts that $R(n)=n$ for every positive multiple
of four. We prove the following asymptotic form.
\begin{theorem}\label{thm}
There is an absolute constant $C$ such that, for every positive integer $n$
divisible by four,
\[
                         n-Cn^{3/4}\le R(n)\le n.
\]
In particular, $R(4m)/(4m)\to1$ as $m\to\infty$.
\end{theorem}

De Launey and Gordon \cite{DG} studied this fixed-length question.
Combining their work with that of Graham and Shparlinski \cite{GS},
de Launey and Levin \cite[Theorem A]{DLL} record the unconditional bound
$R(n)\ge n/2-O_\eps(n^{113/132+\eps})$ for $4\mid n$.
The factor $1/2$ has a simple explanation for constructions that place two
Hadamard matrices side by side. If their orders sum to $n$, at most the
smaller of the two row counts can be retained. Nor does a Hadamard matrix of order
$n+r$ immediately help. If deleting $r>0$ columns leaves some rows
orthogonal, those rows must also be orthogonal on the deleted columns.
At most $r$ of them can survive.

Our construction starts with a square sign matrix of order slightly
\emph{below} $n$. We prescribe its row inner products so that two short
blocks of extra columns bring the length to exactly $n$ and make the
rows orthogonal at the same time.

\paragraph{Binary codes.}
Let $A_2(n,d)$ denote the largest size of a binary code of length $n$ and
minimum distance at least $d$. The relation to the Plotkin bound was
studied by de Launey and Gordon \cite{Plotkin}.
\begin{corollary}\label{code}
For positive even $n$,
\[
 n-R(n)\ \le\ 2n-A_2(n,n/2)\ \le\ 2\bigl(n-R(n)\bigr).
\]
Consequently $A_2(n,n/2)=2n-O(n^{3/4})$ along multiples of four.
\end{corollary}
\begin{proof}
Encode the two symbols by signs. Distance at least $n/2$ means that
distinct vectors have nonpositive inner product. Taking both signs of
each member of an orthogonal family gives $A_2(n,n/2)\ge 2R(n)$.

For the converse we give a short argument related to Kuperberg's
orthogonal decomposition \cite[Theorem 3]{Kup}. In a dependent code,
choose a minimally dependent subset $S$. Its dependence has coefficients
of one sign. Otherwise, moving the negative terms to the other side
would give equal vectors with nonpositive inner product. Both would be
zero, contrary to minimality. Taking inner products of the positive
dependence with any vector outside $S$ now shows that this vector is
orthogonal to every member of $S$.

Remove $S$ and repeat until the remainder is independent. Each removal
decreases size minus rank by exactly one, since the removed span is
orthogonal to the remainder and has dimension $|S|-1$. One vector from
each removed set gives an orthogonal family. Hence the initial size
minus rank is at most $R(n)$, proving $A_2(n,n/2)\le n+R(n)$.
\end{proof}

\section{Two exceptional directions}\label{reduction}
Let $v_0,v_1$ be orthogonal sign columns of length $t$ and put
$Q_j=v_jv_j\T$. Suppose a square sign matrix $S$ of order $th$ satisfies
\begin{equation}\label{target}
 SS\T=I_h\otimes\bigl(nI_t-s_0Q_0-s_1Q_1\bigr).
\end{equation}
The diagonal gives $th=n-s_0-s_1$. If each $s_j$ is a Hadamard order
at least $h$, choose $h$ rows $P_j$ of a Hadamard matrix of order $s_j$.
Then
\[
 A=\bigl[\,S\ \mid\ P_0\otimes v_0\ \mid\ P_1\otimes v_1\,\bigr]
 \qquad\text{satisfies}\qquad AA\T=nI_{th},
\]
since the $j$th appended block contributes $s_jI_h\otimes Q_j$.
In particular, the size condition on the two Hadamard orders follows from
\begin{equation}\label{width}
 s_0,s_1\ge N:=\frac{n}{t+2},
\end{equation}
for then $h=(n-s_0-s_1)/t\le N$. We will have $t\asymp n^{1/4}$
and $s_j\sim N$, so the number of rows lost is $s_0+s_1=O(n^{3/4})$.

\paragraph{Constructing the square matrix.}
Write $n=4m$ and take $m$ sufficiently large. Set
$k=\lfloor(\log_2 m)/64\rfloor$, $g=2^k$ and $K=g^2$.
Write $\nu_2(u)$ for the exponent of two in $u$.
The following lemma, proved in Sections~\ref{aux} and~\ref{assembly},
reduces \eqref{target} to a sum of squares of small matrices.

\begin{lemma}\label{realize}
Every positive integer $s\le4m$ with $\nu_2(s)\ge k/2$ is a Hadamard order.
If $\nu_2(m)<k/2$, there are nonnegative integers $d,B_0,B_1=O(g^3)$,
depending only on $m$, satisfying
$d\equiv m\pmod{32K}$ and $g\mid B_1$, with the following property.

Let $R$ be a permutation matrix with $R^2=I_t$ and $Rv_j=(-1)^jv_j$
for $j=0,1$. Let $L_\nu$ be a bounded number of symmetric sign matrices
of order $t$ such that the $L_\nu,R,Q_0,Q_1$ commute pairwise.
For any integers $0\le l_\nu\le4m$, there are a positive integer $h$
and a sign matrix $S$ of order $th$ satisfying
\begin{equation}\label{power}
 SS\T=I_h\otimes\left(dD^2+B_0Q_0^2+B_1Q_1^2
                       +4K\sum_\nu l_\nu L_\nu^2\right),
 \qquad D=Q_0-2I_t.
\end{equation}
\end{lemma}

Here $D$ is a sign matrix and
$D^2=4I_t+(t-4)Q_0$, while $Q_j^2=tQ_j$. Thus the first three
terms in parentheses give $4dI_t$ plus terms on the two exceptional
directions. By the congruence for $d$, the remaining scalar contribution is
\begin{equation}\label{dM}
 n-4d=128KM,\qquad M=\frac{m-d}{32K}\in\mathbb Z.
\end{equation}
We now construct this contribution, keeping track of the two exceptions.
If $\nu_2(m)\ge k/2$, the first assertion of the lemma already gives
$R(n)=n$, so assume $\nu_2(m)<k/2$.

\section{Choosing the small matrices}\label{local}
Let $P\equiv1\pmod4$ be prime and put $t=4P$. Write
\[
 \Delta=\frac{n}{t^2},\qquad
 \rho_0=-(t-4)d-tB_0,\qquad \rho_1=-tB_1 .
\]
The $\rho_j$ are the coefficients of $-Q_j$ contributed by the first
three terms in \eqref{power}. For now assume
\begin{equation}\label{scale}
 P\longrightarrow\infty,\qquad P^3=o(M),\qquad tg^3=o(\Delta).
\end{equation}
We will choose $P$ and a second prime $p$ in Section~\ref{primes}.

\subsection{Four groups of coordinates}
Index the rows and columns of the Walsh matrix of order four by
$\F_2^2$. Its column $f_j$ has entries $(-1)^{j\cdot x}$, where the low
bit of $j\in\{0,1,2,3\}$ comes first. Put $F_j=f_jf_j\T$.
On $\F_P$ let $U_{xy}=\psi(x-y)$, where $\psi$ is the quadratic
character extended by $\psi(0)=0$. With $J=\one\one\T$ of order $P$,
\[
 U\T=U,\qquad U\one=0,\qquad U^2=PI_P-J .
\]
Indeed, for $x\ne y$ the ratio $(x-z)/(y-z)$ takes every field value
except $1$ once as $z$ ranges over $\F_P\setminus\{y\}$. The inner
product of these two rows is therefore $-1$.

Group $j$ is the space $f_j\otimes\R^P$. It splits into a constant
direction $f_j\otimes\one$ and a contrast space $f_j\otimes\one^\perp$.
For $j=0,1$ take $v_j=f_j\otimes\one$. Let $R$ flip the first bit of
the Walsh row index, acting trivially on $\F_P$. It acts on group $j$
by $(-1)^j$. All the matrices below commute as required in
Lemma~\ref{realize}, since the $F_j$ are multiples of orthogonal
projections and $U,J,I_P$ commute.

\subsection{A table of multiplicities}
The aim is to supply $M$ units of $128K$ on each space except the two
exceptional directions. To vary the contributions on the two kinds
of spaces separately, use a pair of matrices for each ordered pair
$(i,j)$ of groups,
\begin{equation}\label{pair}
       F_i\otimes U+F_j\otimes I_P,\qquad F_i\otimes U-F_j\otimes I_P .
\end{equation}
Both are sign matrices because the summands have complementary supports.
Give them the same multiplicity $r_{ij}$ in \eqref{power}. Their squares
add to $8F_i\otimes(PI_P-J)+8F_j\otimes I_P$, including when $i=j$.
As $F_i$ acts by $4$ on $f_i$, each unit of $r_{ij}$ contributes $P$
units on the contrasts of group $i$ and one unit on all of group $j$.

Let $x_j,y_j$ be the row and column sums of $(r_{ij})$, respectively.
So far the contrasts of group $j$ receive $Px_j+y_j$ and the constant
direction receives $y_j$. For the last two groups we can adjust these
totals with the sign matrices $F_j\otimes(J-2I_P)$ and $F_j\otimes J$.
Give them multiplicities $2u_j$ and $2z_j$, setting
$u_0=u_1=z_0=z_1=0$. The resulting contributions in units of $128K$ are
\begin{equation}\label{totals}
\begin{array}{c|l}
 \text{space in group }j&\text{contribution}\\ \hline
 \text{contrasts}&Px_j+y_j+4u_j\\
 \text{constant direction}&y_j+(P-2)^2u_j+P^2z_j .
\end{array}
\end{equation}

\begin{lemma}\label{counts}
Under \eqref{scale}, for all sufficiently large $m$ there are nonnegative
integer multiplicities giving $M$ on all contrasts and on the constant
directions of groups $2,3$. Moreover, we may prescribe $x_0$ modulo $P$
arbitrarily while keeping $x_j=M/P+O(P)$ for $j=0,1$.
\end{lemma}
\begin{proof}
Since the row and column totals agree, summing the contrast equations
gives $(P+1)\sum_j x_j=4(M-\sum_j u_j)$. Set $u_2=u$ equal to the
least residue of $M$ modulo $P+1$, and $u_3=0$. The required total is
now the integer $E=4(M-u)/(P+1)$. In groups $2,3$, equating the two
rows of \eqref{totals} also forces
\[
                 x_j=(P-4)u_j+Pz_j .
\]
Thus $x_2\equiv-4u$ and $x_3\equiv0\pmod P$. As $E\equiv4(M-u)\pmod P$,
it remains to arrange $x_0+x_1\equiv4M\pmod P$.

Take $x_0$ largest at most $M/P$ in the prescribed class, and $x_1$
largest at most $M/P$ satisfying that last congruence. Put
$V=E-x_0-x_1$. Take $x_2$ largest at most $V/2$ in its class and
$x_3=V-x_2$. Define
\[
 y_j=M-Px_j-4u_j\quad(0\le j\le3),\qquad
 z_j=\frac{x_j-(P-4)u_j}{P}\quad(j=2,3).
\]
All are integers. For $j=0,1$ we have $x_j=M/P+O(P)>0$ and
$0\le y_j<P^2$. For $j=2,3$ we have
\[
 x_j=\frac MP-\frac{2M}{P(P+1)}+O(P),\qquad
 y_j=\frac{2M}{P+1}+O(P^2).
\]
Since $P^3=o(M)$ and $u\le P$, these $x_j,y_j,z_j$ are positive
for large $m$. Finally $\sum_j y_j=4M-PE-4u=E$. Pair a list with
$x_i$ copies of each $i$ and a list with $y_j$ copies of each $j$
in any order. The numbers of resulting pairs $(i,j)$ give the table.
\end{proof}

\section{Completing the construction}\label{primes}
In groups $0,1$ the constant directions still lack $M-y_j=Px_j$ units
each, before accounting for $\rho_j$. Since $Q_j$ acts on $v_j$ by $t$,
the coefficient of $-Q_j$ in the deviation from $nI_t$ is now
$128KPx_j/t+\rho_j=32Kx_j+\rho_j$. Adding $Q_j$ itself with
multiplicity $b_j$ in \eqref{power} reduces this coefficient by $4tKb_j$.
Thus the two widths in \eqref{target} are
\begin{equation}\label{sj}
               s_j=32Kx_j+\rho_j-4tKb_j\qquad(j=0,1).
\end{equation}

\paragraph{Choosing the widths.}
Suppose there is a prime $p$ with
\begin{equation}\label{prime}
 N<p\le N+\Delta/8,\qquad p\equiv \rho_0-1\pmod{16K}.
\end{equation}
We use the freedom in the row sum $x_0$ to get the Paley order $p+1$.
The other width will be divisible by $g$, so we can use the first part
of Lemma~\ref{realize}.

To take $s_0=p+1$, apply Lemma~\ref{counts} with $x_0$ prescribed by
\[
 2x_0\equiv (p+1-\rho_0)/(16K)\pmod P .
\]
The quotient is integral by \eqref{prime}, and $P$ is odd.
Since $4tK=16KP$, this congruence gives an integral $b_0$ in \eqref{sj}.
Take $s_1$ to be the unique integer in $[N,N+4tK)$ congruent to
$32Kx_1+\rho_1$ modulo $4tK$, giving an integral $b_1$.

As $4tK=o(\Delta)$ by \eqref{scale}, both widths lie in $[N,N+\Delta/4]$
for large $m$.
For $j=0,1$,
\[
 32Kx_j+\rho_j=n/t+O(d/t+KP+tg^3)=n/t+o(\Delta),\qquad
 n/t-N=\frac{2n}{t(t+2)}\sim 2\Delta.
\]
In particular, for sufficiently large $m$ the unadjusted widths
$32Kx_j+\rho_j$ exceed $N+\Delta$, whereas $s_j\le N+\Delta/4$.
This proves $b_j>0$. All multiplicities are at most $4m$ for large $m$ since
the table entries and $z_j$ are $O(M/P)$, $u\le P$ and $b_j=O(\Delta/(tK))$.
Only a bounded number of matrices occur, so Lemma~\ref{realize} applies.

Since $g\mid B_1$, we have $g\mid s_1$, so Lemma~\ref{realize} gives a
Hadamard matrix of order $s_1$. Also $4\mid \rho_0$, so $p\equiv3\pmod4$.
For this prime the same character calculation as above gives a skew
matrix $U_p$ with $U_pU_p\T=pI-J$ and zero row sums. The Paley construction~\cite{Paley} therefore gives
\[
 H=\begin{pmatrix}1&\one\T\\\one&U_p-I_p\end{pmatrix},
 \qquad HH\T=(p+1)I_{p+1}.
\]
This supplies order $s_0$. Equations \eqref{target} and \eqref{width}
now give $n-O(n/t)$ orthogonal rows.

\begin{proof}[Proof of Theorem~\ref{thm}, assuming Lemma~\ref{realize}]
We use Thorner and Zaman \cite[Corollary 3.1 and (3.2)]{TZ}.
For powers of two $Q\to\infty$, uniformly in odd classes, the interval
$(x-H,x]$ contains a prime in the specified class modulo $Q$ if
$3\le H<x$ and $H/\varphi(Q)\ge x^{7/12+\xi}$ for fixed $\xi>0$
and sufficiently large $x$. Indeed the radical is $2$, so their criterion
preceding (3.2) excludes the exceptional zero, and the relative error
in (3.2) tends to zero.

Take $Q=16K\asymp m^{1/32}$. First apply this statement on
$(m^{1/4},2m^{1/4}]$ in class $1$ to obtain $P$. Here
$H/\varphi(Q)\asymp m^{7/32}$. Now $M\asymp m^{31/32}$,
$P^3\asymp m^{3/4}$, $tg^3\asymp m^{19/64}$ and $\Delta\asymp m^{1/2}$,
so \eqref{scale} holds. Apply the same statement with $x=N+\Delta/8$,
$H=\Delta/8$ in class $\rho_0-1$ to obtain \eqref{prime}. This time
$H/\varphi(Q)\asymp m^{15/32}$ and $x\asymp m^{3/4}$.
With $\xi=1/48$ the required exponents of $m$ in the two applications
are $29/192<7/32$ and $29/64<15/32$, respectively.
Since $t=4P\asymp m^{1/4}$, the
deficit is $O(n^{3/4})$. Increasing the constant covers the finitely
many remaining orders.
\end{proof}

\section{Auxiliary matrices}\label{aux}
We turn to Lemma~\ref{realize}. Our first task is to represent each
multiplicity by a small family of commuting skew-symmetric matrices on
disjoint supports. A second family will cancel the cross terms in the
Gram matrix. We use the sparse Golay length idea of Mark~\cite{Mark}
and the tensor construction in Kolpakov~\cite[Lemma 8]{Kol}. We give
the ingredients explicitly.

\subsection{From integers to skew-symmetric matrices}
A sign word of length $a$ is a polynomial
$f(z)=\sum_{j=0}^{a-1} f_jz^j$ with $f_j\in\{-1,1\}$. Write
$f^*(z)=f(z^{-1})$. The length of a list is the sum of its word lengths,
and the empty list has length zero.

\begin{lemma}\label{words}
Uniformly for integers $0\le l\le4m$, there is a list of $o(k)$ sign
words of total length $l$ satisfying $\sum_f ff^*=l$.
\end{lemma}
\begin{proof}
A Golay complementary pair of length $a$ has $ff^*+hh^*=2a$.
The following pairs of lengths $2$ and $10$ are checked by multiplication,
with coefficients written in increasing order of degree.
\[
\begin{array}{c|c}
 f&h\\ \hline
 (+,+)&(+,-)\\
 (+,+,-,+,-,+,-,-,+,+)&(+,+,-,+,+,+,+,+,-,-)
\end{array}
\]
Lengths multiply by the Golay product construction~\cite{Turyn}.
Given a pair $(f,h)$ of length $a$ and a second
pair of length $b$, write $C,D$ for the latter evaluated at $z^a$.
Put $u=(f+h)/2$, $v=(f-h)/2$, and $\widetilde u=z^{a-1}u^*$, likewise for $v$.
Then $uC+vD,-\widetilde v C+\widetilde u D$ are sign words by disjoint supports.
Their squared norms sum to $(uu^*+vv^*)(CC^*+DD^*)=2ab$.

Consequently every $2^i10^j$ with $i,j\ge0$ occurs, using also the trivial
pair of length one. Given $0<\eta<1$, every sufficiently large $x$ has such
a length in $[(1-\eta)x,x]$. Indeed, the fractional parts of $j\log_2 10$
are dense. Take a finite initial segment with circular gaps smaller than
$-\log_2(1-\eta)$ and use the point preceding $\log_2 x$ modulo one.
For large $x$ the required $i$ is nonnegative. Greedy subtraction from
$\lfloor l/2\rfloor$ now uses at most $\log(2m)/\log(1/\eta)+O_\eta(1)$ pairs,
finishing with unit lengths. Add a singleton word if $l$ is odd. Letting
$\eta$ decrease proves the assertion.
\end{proof}

\paragraph{Skew matrices with disjoint supports.}
For any finite collection of lists of lengths $l_\nu$, put $q=1+2\sum_\nu l_\nu$.
Let $z$ now be the cyclic shift on $2q$ coordinates with one negative wraparound,
so $z^{2q}=-I$ and $z\T=z^{-1}$. Translate the words to consecutive disjoint
intervals partitioning $1,\ldots,(q-1)/2$. Translation preserves $ff^*$.
For each translated word use
\begin{equation}\label{skew}
 f-f^*,\qquad z^q(f+f^*).
\end{equation}
These are commuting skew matrices. Each exponent $a$ in the partition accounts
for $a,2q-a,q+a,q-a$. These sets partition all exponents except $0,q$ modulo
$2q$. Thus the matrices in \eqref{skew}, together with $I,z^q$, partition
the square by their supports and all nonzero entries are signs. Since
$(z^q)\T=-z^q$, for each list separately we have
\begin{equation}\label{norm}
 \sum_{U\text{ from list }\nu} UU\T=4l_\nu I.
\end{equation}
Indeed the two terms from a word contribute $4ff^*$.

\subsection{Binary coefficients and anticommuting matrices}
Write $W=\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$,
$J_0=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$,
$W_k=W^{\otimes k}$ and
\[
 S_j=I_{2^{k-j-1}}\otimes J_0\otimes W^{\otimes j}\quad(0\le j<k),
 \qquad C(u)=\sum_{j:\,u_j=1} S_j\quad(0\le u<g),
\]
where $u_j$ are binary digits, starting with the least significant.
Together with $I_g$ the $S_j$ partition the square according to the first
differing bit from the left. They are skew, have row Gram $2^jI$, and
anticommute with each other and with $W_k$ since $WJ_0=-J_0W$.
Hence $C(u)C(u)\T=uI$. In particular, for $0\le r<g$,
\begin{equation}\label{AB}
 A=C(r),\qquad B=I_g+C(g-1-r)
\end{equation}
have disjoint complementary supports, row Grams $rI,(g-r)I$, and
$AB\T+BA\T=0$. Both $AW_k\T$ and $BW_k\T$ are symmetric.

\begin{lemma}\label{anti}
Given a run of $4f$ consecutive positions among the $k$ bits, there are $f+1$ pairwise anticommuting
symmetric Hadamard matrices of order $g$ commuting with $W_k$ and
anticommuting with every $S_j$ outside the run.
\end{lemma}
\begin{proof}
We use the matrices of Kolpakov \cite[Lemma 8]{Kol}.
On $x=(a,b,c,d)\T,y\in\F_2^4$ set $H_{xy}=(-1)^{Q(x)+x\T M y+Q(y)}$
using these rows and polynomials.
\[
\begin{array}{c|c|l}
 &\text{rows of }M&Q\\ \hline
 E&1000,\ 0100,\ 0010,\ 0001&0\\
 F&0011,\ 0111,\ 1100,\ 1101& b+ab+bd+cd\\
 G&1011,\ 0111,\ 1110,\ 1101& ab+ac+bd+cd
\end{array}
\]
All three $M$ are symmetric and invertible. Thus $E=W_4$ and
$E^2=F^2=G^2=16I$. Direct multiplication gives $EF=FE$, $EG=GE$,
$FG=-GF$. For an explicit finite check, for each $x,y$ and each pair
$(M,Q),(M',Q')$, sum
\[
 (-1)^{Q(x)+Q'(y)}\sum_{z\in\F_2^4}
 (-1)^{Q(z)+Q'(z)+z\T(Mx+M'y)}.
\]
Subtract the reversed product for the first two pairs and add it for the third.
Each resulting array vanishes identically.
On the run use the $f+1$ products
$G^{\otimes i}\otimes F\otimes E^{\otimes(f-i-1)}$ for $0\le i<f$,
and $G^{\otimes f}$. Use $W$ elsewhere. Two products have exactly one
tensor position pairing $F$ with $G$. A bit $j$ outside the run sees the entire run either as an
identity or as Walsh factors, so the only minus sign comes at $j$.
\end{proof}

\paragraph{Orders divisible by a large power of two.}
Every positive integer $s\le4m$ with $\nu_2(s)\ge k/2$ is a Hadamard order
for sufficiently large $m$, as claimed in Lemma~\ref{realize}.
Write $s=2q\,2^e$ with $q$ odd.
Take one list of length $(q-1)/2$ and include $z^q$ among its skew
matrices $\mathcal U$. Lemma~\ref{anti} with $e$ bits and a run of $4\lfloor e/4\rfloor$ bits gives distinct
$H_U$ for $U\in\mathcal U$ since $|\mathcal U|=o(k)$ and $e\gg k$.
The sign matrix
\[
 I_{2q}\otimes W_e+\sum_{U\in\mathcal U} U\otimes H_U
\]
has Gram $sI$ by \eqref{norm}. The identity cross terms vanish by commutation
with $W_e$ and skew-symmetry. The other cross terms vanish by commutation
of the shifts and anticommutation of the $H_U$.

\section{Proof of the matrix construction}\label{assembly}
It remains to prove the second assertion of Lemma~\ref{realize}.
We first choose $d,B_0,B_1$, then construct the matrix in a common
eigenbasis, and finally check that its entries in the original basis are signs.

\subsection{Matching the residue of \texorpdfstring{$m$}{m}}
Put $v=\nu_2(m)<k/2$ and write $m=g w+r$ with $0\le r<g$.
Let $c$ be the least nonnegative residue of $w$ modulo $2^{v+2}$.
Partition the $k$ bit positions among three masks $c,c_0,c_1$ as follows.
Split positions $v+2,\ldots,k-1$ into two consecutive runs as evenly as
possible, one for $c_0$ and one for $c_1$. Give $c_0$ every lower position
not used by $c$. Then $c+c_0+c_1=g-1$, and each $c_b$ contains a run of
at least $k/4-2$ ones.

Choose $0\le\ell<8g$ satisfying
\[
                  r\ell\equiv (w-c)/4\pmod{8g}.
\]
Indeed $\gcd(r,8g)=2^v$ divides $(w-c)/4$. Set
\begin{equation}\label{small}
\begin{aligned}
 d&=r+gc+4\ell gr,\\
 B_0&=g-r+gc_0+4\ell g(g-r)+K,\qquad B_1=gc_1 .
\end{aligned}
\end{equation}
Now $m-d=g(w-c-4\ell r)$ is divisible by $32K$, and $g\mid B_1$.
All three numbers are $O(g^3)$ since $\ell<8g$ and $r,c,c_0,c_1<g$.
Their sum is $(2+4\ell)K$.

\subsection{The common eigenbasis}
The matrices $R,Q_0,Q_1,L_\nu$ are real symmetric and commute.
Choose a common orthonormal eigenbasis containing $v_j/\sqrt t$ for
$j=0,1$. For a basis vector indexed by $i$, denote its eigenvalues by
\[
 R:\ (-1)^{\chi(i)},\qquad Q_j:\ t\delta_{ij},\qquad
 D:\ \lambda_i=t\delta_{i0}-2,\qquad L_\nu:\ \mu_{\nu i},
\]
where $\delta_{ij}$ indicates the direction $v_j/\sqrt t$ and
$\chi(i)\in\{0,1\}$. In particular $\delta_{ij}=0$ unless $\chi(i)=j$.

We construct an $h$-by-$h$ array of $t$-by-$t$ sign blocks diagonal in
this basis. Replacing each block by its $i$th eigenvalue gives a matrix
$M_i$ of order $h$. The basis change within blocks followed by a permutation
of coordinates transforms the array into $\bigoplus_i M_i$.
Consequently \eqref{power} is equivalent to
\begin{equation}\label{scalar}
 M_iM_i\T=\left(\lambda_i^2d+t^2\sum_{j=0}^1\delta_{ij}B_j+
                    4K\sum_\nu l_\nu\mu_{\nu i}^2\right)I_h
 \qquad\text{for every }i .
\end{equation}

One observation lets us choose signs independently on the two classes
$\chi(i)=0,1$. For a block $L$ and desired signs $\sigma_0,\sigma_1$,
use $\sigma_0 L$ if the signs agree and $\sigma_0 RL$ otherwise.
Left multiplication by $R$ permutes rows, so both choices are sign
matrices and have the required eigenvalues.

\subsection{Construction and verification}
Set $q=1+2(\ell+\sum_\nu l_\nu)$ and $h=2qK$.
Use Lemma~\ref{words} and \eqref{skew} for one list of length $\ell$
and one of length $l_\nu$ for each $\nu$.
For class $b$, Lemma~\ref{anti} applied to a run of ones in $c_{1-b}$, shortened by at most three bits to a multiple of four, supplies
$\gg k$ matrices anticommuting with both $X=C(c)$ and $X_b=C(c_b)$.
Use distinct ones $H_U^b$ for the skew shifts $U$, including $z^q$.
The number needed is $o(k)$ by Lemma~\ref{words}, since the number of
lists is bounded.

With $A,B$ from \eqref{AB}, put
\[
 T_i=\lambda_i A+t\delta_{i0}B,\qquad
 Y_i=\lambda_i X+t\delta_{i0}X_0+t\delta_{i1}X_1.
\]
Define $M_i=\sum_U U\otimes R_i(U)$, with the following coefficients
for $b=\chi(i)$.
\[
\begin{array}{c|l}
 U & R_i(U)\\ \hline
 I_{2q} & Z_i=I_g\otimes T_i+Y_i\otimes W_k\\
 \text{from the }\ell\text{ list}& H_U^b\otimes T_i\\
 z^q & t\delta_{i0}H_U^b\otimes W_k\\
 \text{from list }\nu & \mu_{\nu i} H_U^b\otimes W_k
\end{array}
\]
\paragraph{Checking the entries.}
These matrices come from a \emph{single} array of sign blocks. In the identity
coefficient the masks $I_g\otimes A$ and $X\otimes W_k$ carry $D$,
$I_g\otimes B$ and $X_0\otimes W_k$ carry $Q_0$, and $X_1\otimes W_k$
carries $Q_1$. Their supports partition the square, and the mask entry sets the sign of the block at each site. For the $\ell$ list
use $D$ or $Q_0$ according to the support of $A$ or $B$. For $z^q$ use
$Q_0$, and for list $\nu$ use $L_\nu$. At each skew site use the corresponding
entries of $H_U^0,H_U^1$ as the two signs in the permutation rule, multiplying
also by the common signs from the shift and the second tensor factor.

\paragraph{Checking the Gram matrix.}
Fix $i$ and suppress it. The disjoint binary masks and \eqref{AB} imply that $TT\T$ and $YY\T$
are scalar matrices. Also $TW_k\T$ is symmetric and $Y$ is skew. Hence the cross terms in $ZZ\T$ vanish.
A skew shift has coefficient proportional to $H\otimes V$ with $V=T$ or $W_k$.
Then
\[
 Z(H\otimes V)\T=H\otimes TV\T+YH\otimes W_k V\T
\]
is symmetric. Indeed, $\delta_{ij}$ can be nonzero only for $j=b$,
so $Y$ is a linear combination of $X$ and $X_b$. Hence $YH=-HY$,
making $YH$ symmetric. This cancels its cross term with the identity
shift. For distinct skew shifts $U,U'$ the product $U(U')\T$ is symmetric,
whereas $R_i(U)R_i(U')\T$ is skew by anticommutation in the first factor
and symmetry in the second. These terms cancel as well.

Finally $TT\T$ has scalar $\lambda_i^2r+t^2\delta_{i0}(g-r)$ and
$YY\T$ has scalar $\lambda_i^2 c+t^2(\delta_{i0}c_0+\delta_{i1}c_1)$.
The identity term contributes the first scalar plus $g$ times the second.
The $\ell$ list adds $4\ell g$ times the first and $z^q$ adds $Kt^2\delta_{i0}$.
Equation \eqref{norm} gives the remaining terms of \eqref{scalar}.
This proves Lemma~\ref{realize}.\hfill$\square$

\paragraph{Use of artificial intelligence.}
OpenAI's ChatGPT and Codex were used extensively to develop the construction,
derive and check the arguments, search the literature, write and run
verification code, and draft and revise the manuscript.

\end{document}